\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={A formula for the projection constant of a root polytope},
 pdfauthor={Simon Watts},
 pdfkeywords={root system, root polytope, projection, fundamental weight, index of connection}}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem*{problem}{Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb{R}}

\newcommand{\Pol}{\mathcal{P}}
\newcommand{\ip}[2]{(#1,#2)}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\conv}{conv}

\title{A formula for the projection constant of a root polytope}
\author{Simon Watts}
\urladdr{https://simonrj.github.io/problems/opac-019.html}
\thanks{ORCID \href{https://orcid.org/0009-0008-1527-2953}{0009-0008-1527-2953}}
\date{2 January 2027. Not peer reviewed}
\begin{document}
\begin{abstract}
Project the root polytope of a root system $\Phi$ orthogonally onto a subspace $U$ spanned by roots. Hopkins and Postnikov showed that the image lies in $\kappa$ times the root polytope of $\Phi\cap U$ for some $\kappa<2$, and Hopkins asked for an interpretation of the least such $\kappa\ge1$ in terms of standard invariants of $\Phi$. We show that for irreducible $\Phi$ this constant is the larger of $1$ and $2-2\,\dist(\alpha,U)^2/|\alpha|^2$, where $\alpha$ is a long root outside $U$ that is nearest to $U$. The maximum over all $U$ is
\[
 \kappa(\Phi)=\max\Bigl(1,\ 2-\min_s\ \frac{|\alpha|^2}{|\alpha_s|^2}\cdot\frac{f(\Phi)}{f(\Phi_s)}\Bigr),
\]
where $s$ runs over the nodes of the Dynkin diagram, $\Phi_s$ is the root system of the diagram without the node $s$, and $f$ is the index of connection. For example $2-\kappa(E_8)=\frac1{30}$ because $f(E_8)=1$ and $f(A_1\times A_2\times A_4)=2\cdot3\cdot5$. The proof does not use the classification of root systems. The formulas have been checked in Lean~4.
\end{abstract}
\maketitle

\section{The problem and the answer}
Let $\Phi$ be a finite, reduced, crystallographic root system that spans the Euclidean space $V$. Its \emph{root polytope} is $\Pol_\Phi=\conv(\Phi)$. A subspace $U\ne0$ of $V$ is called a \emph{$\Phi$-subspace} if it is spanned by roots. Then $\Phi\cap U$ is a root system in $U$. Let $\pi_U$ be the orthogonal projection onto $U$, and define
\[
 \kappa(\Phi,U)=\min\{\kappa\ge1:\ \pi_U(\Pol_\Phi)\subseteq\kappa\,\Pol_{\Phi\cap U}\},\qquad
 \kappa(\Phi)=\max_U\kappa(\Phi,U).
\]
Hopkins and Postnikov~\cite{HP} proved $\kappa(\Phi)<2$ type by type and computed the values. Cellini and Marietti~\cite[Section~7]{CM} reduced the bound to one inequality for each simple root. They expressed the constant in it by fundamental weights and highest roots of the components of a smaller diagram. Li~\cite{Li} gave a proof of $\kappa(\Phi)<2$ without the classification. Li showed that the projection $p$ of a root $\alpha\notin U$ lies in $2|p|^2/|\alpha|^2$ times $\Pol_{\Phi\cap U}$. In 2019 Hopkins~\cite{H} posed the following problem.
\begin{problem}
Give a root-system-theoretic interpretation of $\kappa(\Phi,U)$ or of $\kappa(\Phi)$, for example in terms of the rank, the Coxeter number, the degrees or the index of connection.
\end{problem}
We assume that $\Phi$ is irreducible. Remark~\ref{rem:red} treats the general case. A root is \emph{long} if no root is longer. So all roots are long if they have the same length. Write $\beta^\vee=2\beta/|\beta|^2$ for the coroot of $\beta$, choose simple roots $\alpha_1,\dots,\alpha_n$, and let $\omega_1,\dots,\omega_n$ be the fundamental weights, so $\ip{\omega_s}{\alpha_t^\vee}=\delta_{st}$. The \emph{index of connection} $f(\Phi)$ is the determinant of the Cartan matrix of $\Phi$. It is also the index of the root lattice in the weight lattice. For $n=1$ we put $f(\varnothing)=1$.

\begin{theorem}\label{thm:slice}
Let $\Phi$ be irreducible and $U$ a $\Phi$-subspace. Then
\[
 \kappa(\Phi,U)=\max\Bigl(\{1\}\cup\Bigl\{2-\frac{2\,\dist(\alpha,U)^2}{|\alpha|^2}:\ \alpha\text{ a long root},\ \alpha\notin U\Bigr\}\Bigr).
\]
\end{theorem}

\begin{theorem}\label{thm:main}
Let $\Phi$ be irreducible, let $\alpha$ be a long root, and for $1\le s\le n$ let $U_s$ be the span of the simple roots other than $\alpha_s$ and $\Phi_s=\Phi\cap U_s$. Its Dynkin diagram is that of $\Phi$ without the node $s$. If $n\ge2$, then
\[
 \kappa(\Phi,U_s)=\max\Bigl(1,\ 2-\frac{|\alpha|^2}{2|\omega_s|^2}\Bigr)
 =\max\Bigl(1,\ 2-\frac{|\alpha|^2}{|\alpha_s|^2}\cdot\frac{f(\Phi)}{f(\Phi_s)}\Bigr).
\]
The largest factor belongs to one of these slices. So
\[
 \kappa(\Phi)=\max\Bigl(1,\ 2-\min_s\frac{|\alpha|^2}{2|\omega_s|^2}\Bigr)
 =\max\Bigl(1,\ 2-\min_s\ \frac{|\alpha|^2}{|\alpha_s|^2}\cdot\frac{f(\Phi)}{f(\Phi_s)}\Bigr).
\]
\end{theorem}
The quotient $|\alpha|^2/|\alpha_s|^2$ is $1$ if $\alpha_s$ is long, and otherwise it is $2$ or $3$. With the usual scaling $|\alpha|^2=2$ the first formula reads $\kappa(\Phi)=\max\bigl(1,\,2-1/\max_s|\omega_s|^2\bigr)$.

Every hyperplane that is spanned by roots is the image of some $U_s$ under the Weyl group (see the proof of Lemma~\ref{lem:far}). So the theorem gives $\kappa(\Phi,U)$ for all hyperplanes $U$. If all roots have the same length, then $\kappa(\Phi)=\max\bigl(1,\,2-f(\Phi)/\max_sf(\Phi_s)\bigr)$. So $2-\kappa(\Phi)$ compares two indices of connection: that of $\Phi$ and the largest one that is left after one node is taken out.

\section{Proofs}
We use the following standard facts. For roots $\beta$ and $\gamma$ the numbers $\ip\beta{\gamma^\vee}$ are integers. Every root is a combination of simple roots with coefficients of one sign, and the same holds for coroots, where the coefficients are integers. Every vector can be moved by the Weyl group $W$ into the closed dominant chamber, and also into its negative.

\begin{lemma}\label{lem:one}
Let $\alpha$ be a long root and $\beta\ne\alpha$ a root. Then $\ip\beta{\alpha^\vee}\le1$.
\end{lemma}
\begin{proof}
If $\ip\beta{\alpha^\vee}\ge2$, then $\ip\beta\alpha\ge|\alpha|^2$, and $|\beta-\alpha|^2\le|\beta|^2-|\alpha|^2\le0$. So $\beta=\alpha$.
\end{proof}

\begin{lemma}\label{lem:long}
If $\Phi$ is irreducible, then $\Pol_\Phi$ is the convex hull of the long roots.
\end{lemma}
\begin{proof}
Let $\beta$ be a root that is not long. The long roots span a $W$-invariant subspace, which is $V$. So some long root $\alpha$ has $\ip\alpha\beta\neq0$, and after a change of sign $\ip\alpha\beta>0$. Put $m=\ip\alpha{\beta^\vee}$. Then $m$ and $\ip\beta{\alpha^\vee}=m|\beta|^2/|\alpha|^2<m$ are positive integers, so $m\ge2$. The reflection $\alpha'=\alpha-m\beta$ is a long root, and
$\beta=\frac2m\bigl(\frac12\alpha+\frac12(-\alpha')\bigr)$. Since $0$ lies in the hull of $\pm\alpha$ and $\frac2m\le1$, the root $\beta$ lies in the hull of the long roots.
\end{proof}

The next estimate is due to Li~\cite{Li}. We include a short proof.
\begin{lemma}[Li]\label{lem:li}
Let $U$ be a $\Phi$-subspace, $\alpha\notin U$ a root and $p=\pi_U(\alpha)$. Then $p\in\frac{2|p|^2}{|\alpha|^2}\,\Pol_{\Phi\cap U}$.
\end{lemma}
\begin{proof}
Let $\beta_1,\dots,\beta_m$ be simple roots of $\Psi=\Phi\cap U$, and let $b_1,\dots,b_m\in U$ be the dual basis, $\ip{b_i}{\beta_j}=\delta_{ij}$. The Weyl group of $\Psi$ fixes $\Pol_\Psi$ and commutes with $\pi_U$. So we may assume $\ip\alpha{\beta_j}\le0$ for all $j$. Put $d=|\alpha|^2/2$ and $s_j=-\ip{\beta_j}{\alpha^\vee}$. Each $s_j$ is an integer, $s_j\ge0$, and
\[
 p=\sum_j\ip\alpha{\beta_j}\,b_j=-d\sum_js_jb_j .
\]
Since $\ip{\beta_i}{\beta_j}\le0$ for $i\neq j$, we have $\ip{b_i}{b_j}\ge0$ for all $i,j$. Hence $|p|^2\ge d^2\sum_js_j^2|b_j|^2$.

The reflections in the roots $\beta_i$ with $i\ne j$ generate a group that fixes $b_j$, and every fixed vector in $U$ is a multiple of $b_j$. The average of the orbit of $\beta_j$ under this group is fixed and has the same inner product with $b_j$ as $\beta_j$, which is $1$. So it is $b_j/|b_j|^2$, and this point lies in $\Pol_\Psi$. Therefore $b_j\in|b_j|^2\,\Pol_\Psi$. Since $\Pol_\Psi=-\Pol_\Psi$ is convex, $p\in r\,\Pol_\Psi$ with
\[
 r=d\sum_js_j|b_j|^2\le d\sum_js_j^2|b_j|^2\le\frac{|p|^2}{d}=\frac{2|p|^2}{|\alpha|^2}.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:slice}]
Let $\Psi=\Phi\cap U$ and $\kappa\ge1$. By Lemma~\ref{lem:long} we have $\pi_U(\Pol_\Phi)\subseteq\kappa\Pol_\Psi$ if and only if $\pi_U(\alpha)\in\kappa\Pol_\Psi$ for every long root $\alpha$. For $\alpha\in U$ this holds since $\kappa\ge1$. Let $\alpha\notin U$ be long and $p=\pi_U(\alpha)$. We show that
\[
 p\in\kappa\,\Pol_\Psi\quad\Longleftrightarrow\quad\kappa\ge\frac{2|p|^2}{|\alpha|^2}.
\]
Lemma~\ref{lem:li} gives one direction, since $0\in\Pol_\Psi$. For the other one consider the linear form $\lambda(x)=2\ip px/|\alpha|^2$ on $U$. For $\beta\in\Psi$ we have $\lambda(\beta)=2\ip\alpha\beta/|\alpha|^2=\ip\beta{\alpha^\vee}\le1$ by Lemma~\ref{lem:one}, since $\beta\in U$ and $\alpha\notin U$. So $\lambda\le1$ on $\Pol_\Psi$, and $p\in\kappa\Pol_\Psi$ implies $2|p|^2/|\alpha|^2=\lambda(p)\le\kappa$.
Finally $|p|^2=|\alpha|^2-\dist(\alpha,U)^2$.
\end{proof}
In other words, Li's estimate is an equality for long roots. For short roots it can be strict. In $C_4$ with the long roots $\pm2e_i$ let $U$ be the span of $e_1-e_2$, $e_2-e_3$ and $2e_4$. For the short root $e_1+e_4$ the estimate gives $\frac53$, but the projection lies in $\frac76\Pol_{\Phi\cap U}$.

\begin{lemma}\label{lem:attained}
For every $s$ there is a long root $\alpha$ with $\ip{\alpha^\vee}{\omega_s}=1$.
\end{lemma}
\begin{proof}
For a root $\gamma$ write $c_t(\gamma)=\ip{\gamma^\vee}{\omega_t}$. This is the coefficient of $\alpha_t^\vee$ in $\gamma^\vee$, so it is an integer. The long roots span $V$, so some long root has $c_s>0$. Among all long roots with $c_s>0$ choose $\alpha$ such that $\sum_tc_t(\alpha)$ is least. Since $c_s(\alpha)>0$, all $c_t(\alpha)$ are nonnegative. From $0<\ip{\alpha^\vee}{\alpha}=\sum_tc_t(\alpha)\ip{\alpha_t^\vee}{\alpha}$ we get a $t$ with $\ip{\alpha}{\alpha_t}>0$.

If $\alpha=\alpha_t$, then $t=s$ and $c_s(\alpha)=1$. Otherwise $\ip{\alpha_t}{\alpha^\vee}=1$ by Lemma~\ref{lem:one}. The reflection $\alpha'$ of $\alpha$ in $\alpha_t$ is long, and $\alpha'^\vee=\alpha^\vee-\alpha_t^\vee$. So $\sum_tc_t(\alpha')<\sum_tc_t(\alpha)$, and by the choice of $\alpha$ we have $c_s(\alpha')\le0$. But $c_s(\alpha')\ge c_s(\alpha)-1$. Hence $c_s(\alpha)=1$.
\end{proof}

\begin{lemma}\label{lem:far}
Let $U$ be a $\Phi$-subspace and $\alpha\notin U$ a long root. Then there is an $s$ with $\dist(\alpha,U)\ge|\alpha|^2/(2|\omega_s|)$.
\end{lemma}
\begin{proof}
Among the subspaces that are spanned by roots, contain $U$ and do not contain $\alpha$, let $H$ be a maximal one. Let $\beta\notin H$ be a root. Then $H+\R\beta$ contains $\alpha$, so $\alpha=h+c\beta$ with $h\in H$ and $c\ne0$, and $\beta\in H+\R\alpha$. Since the roots span $V$, we get $V=H+\R\alpha$, and $H$ is a hyperplane. Since $\dist(\alpha,U)\ge\dist(\alpha,H)$, it suffices to treat $H$.

Let $v\ne0$ be perpendicular to $H$. We apply an element of $W$ and assume that $v$ is dominant. Let $T$ be the set of all $t$ with $\ip v{\alpha_t}>0$. If a root $\beta=\sum_tn_t\alpha_t$ lies in $H$, then $0=\ip v\beta=\sum_tn_t\ip v{\alpha_t}$. All $n_t$ have the same sign, so $n_t=0$ for $t\in T$. Therefore $H$ lies in the span of the $\alpha_t$ with $t\notin T$. This space has dimension $n-|T|$, and $T\ne\varnothing$. So $|T|=1$, say $T=\{s\}$, and $v$ is a multiple of $\omega_s$. Hence
\[
 \dist(\alpha,H)=\frac{|\ip\alpha{\omega_s}|}{|\omega_s|}=\frac{|\alpha|^2}{2}\cdot\frac{|\ip{\alpha^\vee}{\omega_s}|}{|\omega_s|}\ge\frac{|\alpha|^2}{2|\omega_s|},
\]
since $\ip{\alpha^\vee}{\omega_s}$ is an integer and is not $0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $n\ge2$. The slice $U_s$ is the hyperplane perpendicular to $\omega_s$. So a long root $\gamma\notin U_s$ has $\dist(\gamma,U_s)=\frac{|\alpha|^2}2\,|\ip{\gamma^\vee}{\omega_s}|/|\omega_s|$, and here $\ip{\gamma^\vee}{\omega_s}$ is a nonzero integer. By Lemma~\ref{lem:attained} the value $1$ occurs. So Theorem~\ref{thm:slice} gives the first formula for $\kappa(\Phi,U_s)$.

Let $M$ be the larger of $1$ and $2-\min_s|\alpha|^2/(2|\omega_s|^2)$. Theorem~\ref{thm:slice} and Lemma~\ref{lem:far} give $\kappa(\Phi,U)\le M$ for every $U$. If $M=1$, then $\kappa(\Phi)=1$, since $\kappa(\Phi,V)=1$. If $n=1$, then $\omega_1=\alpha_1/2$ and $M=1$. Otherwise $M=\kappa(\Phi,U_s)$ for a node $s$ where the minimum is attained. This proves $\kappa(\Phi)=M$.

Let $C=\bigl(\ip{\alpha_s}{\alpha_t^\vee}\bigr)_{s,t}$ be the Cartan matrix. If $\omega_s=\sum_tm_{st}\alpha_t$, then $\delta_{st}=\ip{\omega_s}{\alpha_t^\vee}=\sum_rm_{sr}C_{rt}$, so $(m_{st})=C^{-1}$. Therefore
\[
 |\omega_s|^2=\sum_tm_{st}\ip{\omega_s}{\alpha_t}=m_{ss}\frac{|\alpha_s|^2}{2}=\frac{|\alpha_s|^2}2\,(C^{-1})_{ss}=\frac{|\alpha_s|^2}2\cdot\frac{f(\Phi_s)}{f(\Phi)}
\]
by Cramer's rule, because $C$ without row and column $s$ is the Cartan matrix of $\Phi_s$. The formulas with $f$ follow.
\end{proof}

\section{Values and remarks}
\begin{table}[h]
\centering
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{llllll}
\toprule
$\Phi$ & $f(\Phi)$ & best node: $\Phi_s$ & $|\alpha|^2/|\alpha_s|^2$ & $f(\Phi_s)$ & $\kappa(\Phi)$\\
\midrule
$A_n$, $a+b=n+1$, $0\le a-b\le1$ & $n+1$ & $A_{a-1}\times A_{b-1}$ & $1$ & $ab$ & $2-\frac1a-\frac1b$\\
$B_n$, $n\ge2$ & $2$ & $A_{n-2}\times A_1$ & $1$ & $2(n-1)$ & $2-\frac1{n-1}$\\
$C_n$, $n\ge3$ & $2$ & $A_{n-1}$ & $1$ & $n$ & $2-\frac2n$\\
$D_n$, $n\ge4$ & $4$ & $A_{n-3}\times A_1\times A_1$ & $1$ & $4(n-2)$ & $2-\frac1{n-2}$\\
$E_6$ & $3$ & $A_2\times A_2\times A_1$ & $1$ & $18$ & $2-\frac16$\\
$E_7$ & $2$ & $A_3\times A_2\times A_1$ & $1$ & $24$ & $2-\frac1{12}$\\
$E_8$ & $1$ & $A_4\times A_2\times A_1$ & $1$ & $30$ & $2-\frac1{30}$\\
$F_4$ & $1$ & $A_2\times A_1$ & $1$ & $6$ & $2-\frac16$\\
$G_2$ & $1$ & $A_1$ & $1$ & $2$ & $2-\frac12$\\
\bottomrule
\end{tabular}
\medskip
\caption{The values of Theorem~\ref{thm:main} for $n\ge2$. For $A_2$ the value is $1$. Hopkins and Postnikov computed the values type by type with the coroots $\Phi^\vee$ in place of $\Phi$, which exchanges $B_n$ and $C_n$.}
\end{table}

\begin{remark}
For a simply laced diagram with a branch node and arms with $p-1$, $q-1$ and $r-1$ nodes the components of $\Phi_s$ at the branch node $s$ are $A_{p-1}$, $A_{q-1}$ and $A_{r-1}$, and $f(\Phi)=pqr\bigl(\frac1p+\frac1q+\frac1r-1\bigr)$. So $2-\kappa(\Phi)=\frac1p+\frac1q+\frac1r-1$ for the types $D_n$ and $E_n$, where the branch node is the best one. For $E_8$ this is $\frac1{30}$. It is a coincidence that $30$ is also the Coxeter number of $E_8$. For $E_7$ the formula gives $\frac1{12}$, and the Coxeter number is $18$.
\end{remark}

\begin{remark}\label{rem:red}
Let $\Phi=\Phi_1\cup\dots\cup\Phi_k$ with irreducible $\Phi_i$ in perpendicular spaces $V_i$. A $\Phi$-subspace is the sum of the spaces $U_i=U\cap V_i$, and the projection of a root of $\Phi_i$ lies in $U_i$. Since $\Pol_{\Phi\cap U}\cap U_i=\Pol_{\Phi_i\cap U_i}$ for $U_i\neq0$, we get $\kappa(\Phi,U)=\max_i\kappa(\Phi_i,U_i)$ over the $i$ with $U_i\ne0$, and $\kappa(\Phi)=\max_i\kappa(\Phi_i)$.
\end{remark}

\begin{remark}
\emph{What is checked by computer.} Theorems~\ref{thm:slice} and~\ref{thm:main} for irreducible $\Phi$ are proved in Lean~4 with Mathlib, with the index of connection defined as the determinant of the Cartan matrix and $f(\Phi_s)$ as the determinant without row and column $s$. The Lean proof uses Li's published Lean files for Lemma~\ref{lem:li}. The table and the remarks are not part of the Lean proof. A separate program computes the table with exact fractions. Source: \url{https://github.com/SimonRJ/simonrj.github.io/tree/main/research/opac-019}.
\end{remark}

\section*{How this paper was made}
Simon Watts chose the problem and directed the work. Anthropic's Claude searched the literature, found the formula and the proof, and wrote the Lean code, the check program and the text. Lean~4 checked both theorems for irreducible root systems. No person has checked the proof yet, so independent review is welcome. Most of all this concerns the definitions in the Lean files, the remarks, and the question whether the formula was known before.

\end{document}